\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newcommand{\one}{\mathbf 1}

\title{Ordered Lifetime Decompositions and Three-Colour Conservation\\in the Initialized Kolakoski Sequence}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct two distinct sign-preserving forward partial injections on the actual pure-pair positions of the classical Kolakoski sequence. In the first, the two signs are ordered jointly and every ancestry chain is finite. Common-age intervals of opposite birth partners form a laminar forest, with strictly younger pure positions in the interior. Consequently the prefix discrepancy equals the signed stock of unequal-lifetime tails up to a one-sided logarithmic error and a fixed bounded term. On this allocation we establish exact terminal-transfer identities and a modulo-three criterion for colour-preserving common-age payments. We also show that any fixed bounded-crossing opposite pairing retaining native birth pairs requires positive lower density of paired-to-singleton activations. A second, alternative allocation uses native pairs alone as sources and has chain size at most two. All three colour classes of the auxiliary walk are matched compatibly, except one opposite-signed unit at each unpaired singleton; each colour's signed long-edge current is two-thirds of the true one-clock discrepancy increment up to bounded error. Uniform finite integer certificates and infinite-ray arguments are used, rather than empirical frequency estimates. Neither signed lifetime stock nor long-edge current is proved sublinear, and half-density remains open.
\end{abstract}

\section{Introduction}
The initialized classical Kolakoski word \(K=122112122122112\ldots\) has its own consecutive run lengths as its letters. The sequence goes back to Oldenburger \cite{oldenburger} and Kolakoski \cite{kolakoski}; Keane's frequency question \cite{keane} asks whether each letter has limiting frequency \(1/2\). The finite derivative of Dekking \cite{dekking} gives a necessary language of smooth words; the approaches of Chv\'atal \cite{chvatal} and Nilsson \cite{nilssonfrequency}, and the uniform factor estimates of Cassaigne and Henry \cite[Proposition 5.1]{cassaigne}, provide quantitative control without assuming the frequency limit.

Steacy \cite[Sections 3--4]{steacy} studies overstrings and boundary relations. Nilsson \cite[Section 2]{nilsson} uses an iterated run tree. Dekking and Keane \cite[Section 1]{dekkingkeane} give the two-block substitution of the Kolakoski word with its first letter removed and emphasize its lack of two-block stability. Della Corte \cite[Sections 2--3]{dellacorte} treats iterated primitives, parity and recurrence. These are antecedents of literal expansion and phase bookkeeping. The problem addressed here is different from the description of the run-length map itself: an ordered allocation of distinct actual positions, with finite sign-preserving chains, joint payments, and the exact effect of unequal lifetimes.

Our earlier local-discrepancy theorem \cite[Theorem 1]{liudiscrepancy} guarantees bounded-length witnesses of arbitrarily large local discrepancy at a set of starts of positive lower density, so that bounded-distance complete opposite-letter cancellation is impossible. Our simultaneous cut-optimality theorem \cite{liucuts} concerns joint matching on two scales. It does not give one sign-preserving ancestry through the successive clocks; conversely the matchings below are not asserted to attain its cut optimum. Paglino's whole-tile matching \cite{pgtiles} and balanced returns \cite{pgreturns} treat matched tiles or fixed-generation equal-height returns, rather than the single finite-chain ancestry of actual pure positions considered here. His level-kernel theorem \cite{pglevels} concerns the decoding group, not the distribution of heads on the initialized ray. His long-prefix theorem \cite{pgprefix} gives a forced occurrence of a particular initial word and large computer-assisted return-distance bounds (when a return exists). We use neither long-prefix recurrence nor a frequency assumption on the heads. Paglino's all-slope local excursion result \cite[Theorem A*]{pgnoaffine} extends the local-discrepancy phenomenon; our activation theorem uses the previously published slope-\(3/2\) result and adds a constraint on actual ancestry. The public abstract of S\'e\'ebold \cite{seebold} describes an even-image block encoding and a further conjecture about letter counts. We cite that related direction on the basis of its abstract, without invoking its results.

Our prior work on smooth-word complexity \cite{liusmooth} concerns the ambient language rather than the actual whole-ray allocation. The positive eigenlaw and multiscale energy approach \cite{liueigen} gives analytic inequalities for the initialized sequence; the present arguments use literal finite counts and conservation of actual endpoints instead. Neither of these papers is a prerequisite for our new constructions.

Our first construction uses a joint ordered reserve, then an oldest-root termination rule. The common-age intervals are laminar even across different ages; they account for only a logarithmic one-sided prefix error. The auxiliary integer walk can be paid on the same graph, with an exact colour obstruction determined by a signed child interval. The absolute population of newly activated singletons cannot be suppressed in any fixed bounded-crossing pairing. Our second construction changes the actual source selection to native births alone and reduces every chain to at most two vertices, with a complete joint three-colour allocation. Its residual is still signed. These two graphs are alternatives, not overlapping supplies. We do not claim a logarithmic bound on total discrepancy, complete cancellation of the long-edge current, or a resolution of half-density.

\section{Clocks and pure births}\label{sec:clock}
Use zero-based indices and set
\[
 B(n)=\sum_{i<n}K_i,\qquad D(n)=2B(n)-3n.
\]
The \(i\)-th actual run is \(K_i\) copies of \(1+(i\bmod2)\), on \([B(i),B(i+1))\). Write the actual consecutive pair types as
\[
 a=11,\quad b=12,\quad c=21,\quad d_*=22.
\]
The types \(a,d_*\) are pure, with ordinary signs \(\sigma=-1,+1\); \(b,c\) are mixed, with mixed signs \(+1,-1\). Define
\begin{equation}\label{eq:clock}
 F(t)=\left\lceil B(2t)/2\right\rceil,\quad d(t)=D(2t)/2,\quad
 m(t)=D(B(2t)),\quad e(t)=m(t)-3d(t).
\end{equation}
The symbol \(d_*\) is a type, not the function \(d\).

\begin{lemma}[Literal rule]\label{lem:literal}
\(F\) is strictly increasing with increments one or two. For \(r(t)=m(t)\bmod2=B(2t)\bmod2\),
\begin{equation}\label{eq:round}
 d(F(t))=\lfloor m(t)/2\rfloor,\qquad e(t)=2d(F(t))-3d(t)+r(t).
\end{equation}
The child types on \([F(t),F(t+1))\) are
\[
\begin{array}{c|cccc}
r&a&b&c&d_*\\\hline
0&b&bc&ac&ad_*\\
1&c&d_*&b&bc
\end{array}
\]
The increments of \(d,m,e\) on the four parent types, respectively, are
\[
 (-1,0,0,1),\qquad(0,1,-1,0),\qquad(3,1,-1,-3).
\]
\end{lemma}
\begin{proof}
The two runs sourced by pair \(uv\) form \(1^u2^v\). Round from their left boundary to the next even cut, deleting the first 1 if the boundary is odd, and append the first 1 of the next two runs if the right boundary is odd. Group the resulting string into twos. This gives the eight displayed literal words. The mixed increment is \(v-u\); its running parity is that of \(B(2t)\). Rounding at an odd boundary adds one 1, hence \(D(2F(t))=m(t)-r(t)\). The other claims follow.
\end{proof}

From the complement-symmetric uniform long smooth-factor estimate of Cassaigne--Henry \cite[Proposition 5.1]{cassaigne} we have, with a fixed constant,
\begin{equation}\label{eq:growth}
 \alpha(v-u)-C\le F(v)-F(u)\le\beta(v-u)+C,\quad
 \alpha=\frac{18749}{12500},\quad \beta=\frac{18751}{12500}.
\end{equation}
Indeed raw factors of length \(2(v-u)\) are smooth, so their letter proportions lie between \(1/2\pm0.00008\) for all sufficiently long factors. Short lengths and the rounding cost are absorbed in \(C\). All \(O(1)\) constants below are uniform in cuts and ages, but may depend on the fixed allocation and its finite initial collar.

\begin{definition}
Group the consecutive mixed events in twos from the initialized origin, so that each group starts at even \(m\). A native birth is the pair of pure children of phase-zero \(d_*\) or of a mixed group \((-,+)\). The single pure child of an equal-sign mixed group is called a nonlocal child.
\end{definition}
\begin{lemma}[Actual pure partition]\label{lem:partition}
Every pure position is one native endpoint or one nonlocal child, uniquely. Native partners are negative then positive, adjacent in the actual pure subsequence, separated by at most eight pair positions. With
\begin{equation}\label{eq:ell}
 \ell(v)=d(v)-\one_{\sigma(v)=-1},
\end{equation}
native partners cross the same lower ordinary level \(\ell\). The two lower mixed levels of the group producing a nonlocal child \(w\) are \(2\ell(w),2\ell(w)+1\), and nonlocal child order is group order.
\end{lemma}
\begin{proof}
Three consecutive pure pairs must alternate, since every run has length one or two. They would form three consecutive complete double runs, giving the forbidden factor 222 in the run lengths. Mixed gaps are therefore at most three. Apply the literal rule to a group from even phase. The types \((+,+),(-,-),(+,-),(-,+)\) produce respectively a positive child at the second event, a negative child at the first, no pure child, and negative then positive children. All intervening pure parents are at odd phase and emit only mixed types. The remaining pure births are the adjacent \(ad_*\) at phase-zero \(d_*\). The partition and adjacency follow. Their shared lower integer level follows by opposite consecutive pure steps. A same-sign group from height \(2k\) has lower mixed levels \(2k,2k+1\) or \(2k-2,2k-1\); by \eqref{eq:round} its child's lower ordinary level is \(k\) or \(k-1\). Actual ordered child intervals give the order claim.
\end{proof}

\section{Ordered termination and laminarity}\label{sec:ordered}
\begin{lemma}[Joint ordered reserve]\label{lem:reserve}
In any actual block of 138 consecutive pair positions, list the signs of equal-sign groups whose first event lies in the block in chronological order. This demand word is a subsequence of the pure-sign word even after deleting any one positive and any one negative pure source. Both signs exist in the block.
\end{lemma}
\begin{proof}
Appendix \ref{app:reserve} gives a finite exhaustive necessary-word certificate, with the possible incoming phase and the conservative outgoing mixed fringe. The exact enumeration covers 217098 surviving pair words and 434196 word/phase rows, all successful after arbitrary joint deletion of one endpoint of each sign. Every actual block survives the required derivative test. The actual group list equals the conservative one or omits its final hypothetical sign.
\end{proof}

\begin{theorem}[One globally ordered terminating ancestry]\label{thm:ordered}
There is a strictly increasing, sign-preserving partial injection \(G\) from actual pure positions to actual nonlocal children. Its arrows point strictly forward, \(|G(y)-F(y)|\le C_0\), and every nonlocal child except finitely many is in its image. Every chain is finite. Except finitely many exceptional chains, roots are paired by actual native births. Writing their successive negative and positive vertices as \(a_h,b_h\), one has \(a_h<b_h<a_{h+1}\) whenever the indicated vertices exist.
\end{theorem}
\begin{proof}
Partition the ray into fixed 138-pair blocks, and assign each same-sign group to the block of its first mixed event. Its second event is at most three pairs later. The selected source in the block would therefore be within a fixed clock displacement of its target by the two-Lipschitz bound on \(F\). By \eqref{eq:growth} discard finitely many initial source blocks so all remaining targets lie in strictly later blocks.

Process source blocks from left to right. When a block is encountered, every incoming arrow is already decided. Each pure vertex has a root coordinate, with each chain visiting the block at most once. Reserve, as terminal, a vertex of smallest root coordinate in each sign. Lemma \ref{lem:reserve} gives an ordered embedding of all group demands among the remaining pure vertices, for instance the earliest greedy embedding. Link each chosen source to its actual group's child. The source and child orders agree within and across blocks. This is a single increasing map on both signs, not two independent ordered maps. Distinct children have unique groups, and distinct source assignments are injective.

If a root's chain were infinite it would visit infinitely many blocks, each time losing reservation to a strictly older same-sign root. That older root terminates and cannot be reserved again. There are only finitely many older root coordinates, a contradiction. Backward ancestry is finite by strict forwardness. Omitted children account for only finitely many exceptional roots, each with a finite chain.

Native partners have bounded gap. By \eqref{eq:growth}, outside a further fixed initial collar \(b_0<G(a_0)\) whenever \(a_0\) continues. Exclude the finitely many early families, whose full chains constitute a finite set. On the remaining families apply the same increasing \(G\) to \(a_0<b_0\) and \(b_0<G(a_0)\) to obtain the asserted inequalities, wherever the required iterates exist.
\end{proof}

An arrow here need not be the literal raw run-parent map. It allocates a true nonlocal child to a nearby pure source, preserving sign and order with bounded displacement from the clock. For each nonexceptional native family write \(L_-,L_+\) for the chain sizes in vertices. Its common-age intervals are \([a_h,b_h]\) for \(0\le h<\min(L_-,L_+)\). Define \(P(T)\) as their number straddling the cut \(a_h<T\le b_h\). The extra vertices of the longer chain (if any), from age \(\min(L_-,L_+)\) on, are its tails. Let \(U(T)\) be the signed tail stock before \(T\) and \(X_D(T)\) the signed stock of the fixed exceptional pure set.

\begin{theorem}[Laminar lifetime decomposition]\label{thm:laminar}
The common-age intervals are laminar; at most one at each age straddles any cut. Every pure vertex strictly inside an age-\(h\) interval has graph age strictly less than \(h\). Uniformly for all \(T\),
\begin{equation}\label{eq:log}
 0\le P(T)\le\frac{\log(T+C_1)}{\log\alpha}+O(1),\qquad
 d(T)=U(T)-P(T)+X_D(T).
\end{equation}
Thus \(d(T)=U(T)+O(\log(T+2))\), with a nonpositive common-age contribution.
\end{theorem}
\begin{proof}
At fixed age, apply the single increasing map to four surviving endpoints of two disjoint native pairs: their strict order is preserved. For ages \(h\ge k\), pull back both intervals by \(k\) steps, which are defined on all four endpoints. One interval is a pair of adjacent pure roots, so earlier endpoints cannot interlace. Applying \(G^k\) preserves containment or disjointness. Different common ages of a single family are also disjoint by Theorem \ref{thm:ordered}. All endpoints are distinct.

If a pure vertex strictly inside an age-\(h\) interval had age at least \(h\), inverse iteration on it and both endpoints would put a pure position between adjacent native roots. Thus every proper nested interval and every interior pure vertex has smaller age. Uniformly \(G(v)\ge\alpha v-C_2\); for sufficiently late \(u\), \(u-C_2/(\alpha-1)\ge1\). On any existing path starting there,
\[
 G^h(u)\ge\alpha^h(u-C_2/(\alpha-1))+C_2/(\alpha-1).
\]
Consequently a crossing interval has age at most \(\log(T+C_1)/\log\alpha+O(1)\). There is at most one per age. Each common pair contributes zero if fully included or fully excluded, and \(-1\) if straddling. The disjoint remaining pure vertices are exactly the unequal-life tails and the fixed finite exception. This proves both assertions of \eqref{eq:log}.
\end{proof}

The logarithmic bound is on actual common-age truncation, not on the unequal-life tails. The half-density question is now a question about their signed stock in this one graph.

\section{Conservation of two distinct unit ledgers}\label{sec:ledger}
An ordinary pure position has two genuine equal signed raw digits. Its auxiliary \(e\)-step consists of three separate ordinal unit crossings of sign \(-\sigma\); a mixed \(e\)-step has one unit of its mixed sign. Colour each auxiliary unit by its lower integer level modulo three. Each pure triple has one unit of each colour. These are two \emph{distinct} ledgers, never identified as three raw digits.

Keep \(G\) of Theorem \ref{thm:ordered}. Match the two ordinary digits of each common-age opposite pair. For a selected source \(y\), \(G(y)=w\), pay the two mixed units of the actual group of \(w\) by the corresponding two colours at \(y\): by Lemma \ref{lem:partition}, their levels modulo three are \(2\ell(w),2\ell(w)+1\), since \(e=m-3d\). Each group and source is unique. Opposite mixed groups pay internally in the same colour; these are all short bounded-span edges, whose signed crossing stock is \(S_e(T)=O(1)\). Leave fixed origin exceptions as separate stocks.

The continuing source retains one auxiliary unit of colour \(\rho(y)=2\ell(G(y))+2\bmod3\), while a terminal retains three. Directly match as many remaining opposite auxiliary units of each common-age pair as possible: one if either continues, three if both terminate. Each such common payment has positive earlier endpoint. With \(Q(T)\) its crossing count and \(P_=(T)\) the number of both-terminal common intervals straddling the cut,
\begin{equation}\label{eq:Q}
 Q=P+2P_=,\qquad 0\le Q\le3P.
\end{equation}
These scalar matches need not preserve colour. Their endpoints are disjoint from all previous short payments, and endpoints of different common-age pairs are distinct.

\begin{theorem}[Exclusive faces and child-clock transport]\label{thm:seam}
Write \(c(I)\) for the signed stock of tail or exceptional pure vertices in the strict interior \(I=(a,b)\) of a common interval. Then
\begin{equation}\label{eq:c}
 c(I)=d(b)-d(a+1).
\end{equation}
Removing all immediate properly nested intervals from an interval's interior gives its exclusive face. If \(f(I)\) is the signed stock of the face, then
\begin{equation}\label{eq:faces}
 c(I)=f(I)+\sum_{J\text{ immediately nested in }I}c(J).
\end{equation}
Each tail or exceptional vertex belongs to one face or the exterior. If both endpoints continue and \(I'=(G(a),G(b))\), then
\begin{align}
 c(I')&=c(I)-\sum_{v\in I,\ v\text{ pure terminal}}\sigma(v),\label{eq:transfer}\\
 \rho(b)-\rho(a)&=2c(I')\pmod3.\label{eq:colour}
\end{align}
With the chosen \(G\) and fixed short mixed payments, all direct common auxiliary matches can also preserve colour if and only if \(c(I')\equiv0\pmod3\) for every both-continuing common pair.
\end{theorem}
\begin{proof}
By laminarity any other common interval has both endpoints in \(I\) or neither. The contained opposite pairs cancel, proving \eqref{eq:c}. Each position is enclosed by only finitely many intervals by \eqref{eq:log}, and there are only finitely many intervals inside a given finite interval. Thus the nested forest is decomposed into disjoint exclusive faces with the exterior; its charge partition gives \eqref{eq:faces}. The nesting children here are not the chronological next-age interval \(I'\).

Global strict monotonicity and the complete target census give a bijection from continuing pure sources in \(I\) to the nonlocal pure positions in \(I'\). Omitted nonlocal targets of the initial source collar precede every selected child. All other pure positions inside \(I'\) are complete native pairs, because their endpoints are adjacent in the pure subsequence and the boundary endpoints of \(I'\) are nonlocal. The native pairs cancel, giving \eqref{eq:transfer}. The lower levels of \(G(a)\) and \(G(b)\) are \(d(G(a)+1)\) and \(d(G(b))\), hence their difference is \(c(I')\) by \eqref{eq:c}. This proves \eqref{eq:colour}.

Each continuing endpoint has one remaining unit, so in the both-continuing case colour preservation is exactly their equality. A terminal triple always contains the other endpoint's required colour if just one continues; if both terminate match all three colours separately. The intervals use disjoint endpoints, proving sufficiency jointly. No other reallocation is ruled out by this criterion.
\end{proof}
The actual lower levels of tail vertices also show why their three colour stocks need care. At a tail vertex \(v\) put \(\ell_U(v)=U(v)-\one_{\sigma(v)=-1}\). The exact ordinary identity in \eqref{eq:log} gives
\[
 2\ell(v)+2\equiv 2\ell_U(v)+2+2(X_D(v)-P(v))\pmod3 .
\]
The signed crossing stock of the tail-only level walk in each of its three residue classes is \(U(T)/3+O(1)\), by telescoping across integer levels. The shift in this formula varies with the actual laminar depth. It does not make the stocks of the true tail colours balanced or permit recolouring.

The face and seam relations use actual distinct vertices, not additional copies of their charge at each enclosing interval. The strict age inequality of Theorem \ref{thm:laminar} makes the colour mismatch in the child strip depend only on strictly younger interior pure vertices. It is not a freedom to recolour already allocated units.

\begin{theorem}[Unequal-life stock and the signed bank]\label{thm:bank}
For an unequal family let \(s\) be the sign of the longer chain, \(x\) the shorter terminal, and \(w_0<\dots<w_{\Delta-1}\) the extra vertices, \(\Delta=|L_+-L_-|\). Put
\[
 A(T)=\sum_{\text{unequal nonexceptional families}}s\,\one_{x<T\le w_{\Delta-1}}.
\]
In the same allocation,
\begin{align}
 e(T)&=-U(T)+2A(T)+Q(T)+S_e(T)+X_e(T),\label{eq:e}\\
 e(T)+d(T)&=2A(T)+2P_=(T)+O(1),\label{eq:ed}\\
 d(F(T))-d(T)&=A(T)+P_=(T)+O(1),\label{eq:drift}
\end{align}
where \(X_e\) is the bounded exceptional stock. The two remaining auxiliary units at \(x\) may then be paid to the first two unused units at the extra vertices, in chronological order. This scalar bank leaves exactly one distinct opposite auxiliary unit associated to each extra ordinary vertex \(w_i\), located at \(w_{\min(i+2,\Delta-1)}\). Write \(\Phi(T)\) for the signed bank crossing and \(L(T)\) for the signed ordinary stock whose vertex precedes \(T\) but whose associated unit does not; the remaining late auxiliary stock \(R_e\) satisfies exactly
\begin{equation}\label{eq:bank}
 R_e(T)+U(T)=L(T),\qquad \Phi(T)+L(T)=2A(T).
\end{equation}
\end{theorem}
\begin{proof}
The interleaving implies \(x<w_0\) in either sign case. At the last common age the shorter terminal had all three units and the longer continuing endpoint one. Their common payment leaves exactly two units of sign \(s\) at \(x\). Each extra vertex has one unused opposite unit except the last, which has three. There is no other unpaid unit in the family. Its auxiliary residual before \(T\) equals minus its ordinary tail stock plus \(2s(\one_{x<T}-\one_{w_{\Delta-1}<T})\). The signed paid crossing stocks and origin exception give \eqref{eq:e}. Substitute \eqref{eq:log}, \eqref{eq:Q}, and \eqref{eq:round} to get \eqref{eq:ed}--\eqref{eq:drift}.

There are \(\Delta+2\) opposite units on the extra vertices. Paying the first two from \(x\) leaves \(\Delta\); their listed positions are exactly as asserted, including \(\Delta=1,2\) with distinct terminal ordinals. This defines a bijection between extra vertices and remaining units, whose stock difference with opposite sign gives the first formula of \eqref{eq:bank}. Before \(x\) and after the final extra vertex both signed currents vanish. Between them there are either two bank edges crossing, one bank crossing plus one shifted association, or two shifted associations; in every case their signed total is \(2s\). For \(\Delta=1\) both bank edges cross until the terminal. Summing disjoint families proves the second formula.
\end{proof}

\begin{corollary}\label{cor:half}
Half-density is equivalent to each of \(U(T)=o(T)\) and \(A(T)=o(T)\) for this fixed allocation.
\end{corollary}
\begin{proof}
Use \eqref{eq:log} for \(U\). For \(A\), \eqref{eq:drift} and the logarithmic bound imply \(d(F(T))-d(T)=o(T)\). For any large cut \(T\) bracket \(F(t)\le T<F(t+1)\), so \(T-F(t)\le1\), and \(T\ge\alpha t-O(1)\). With \(M=\limsup|d(T)|/T<\infty\), this gives \(M\le M/\alpha\), hence \(M=0\). Conversely \(d=o(T)\) gives the asserted small drift and \(A=o(T)\) using relative clock growth. The even pair discrepancy and raw discrepancy differ only by scaling and a one-letter collar.
\end{proof}
The active-family intervals need not be laminar. In particular the two-unit capacity per family gives no logarithmic bound on \(A\), \(\Phi\), or \(L\).

\section{Mandatory singleton activation}\label{sec:activation}
Fix any disjoint static opposite-sign pairing of pure positions that includes every genuine native birth pair and whose other edges join nonlocal children. Write \(S_0\) for its unmatched positions (singletons), \(s_0^*(T)\) for their signed stock, and \(N_S(T)\) for their count before \(T\). Assume a fixed bound \(W\) on the number of matched edges crossing any pair cut. Bounded span suffices, but is not required. Then \(d(T)=s_0^*(T)+p(T)\), where \(p\) is the signed matched-pair crossing with \(|p|\le W\).

Use any genuine sign-preserving forward partial injection of the type above, covering all nonlocal children except a fixed finite origin set, with displacement bounded from \(F\). For this argument strict order and finite forward lifetime are not needed. Keep singleton-to-singleton arrows only. A singleton without such a predecessor is an activation; one without such a successor is a deactivation. Let \(N_B(T)\) be the activation count and \(b(T),z(T)\) the signed activation and deactivation stocks.

\begin{theorem}[Mandatory activation and continuity]\label{thm:activation}
For a fixed crossing bound \(W\) there is \(c_W>0\) such that
\[
 \liminf_{T\to\infty}N_S(T)/T\ge c_W.
\]
For every fixed integer \(H\ge1\) with \(\alpha^{-H}<c_W\),
\begin{align}
 \liminf_{T\to\infty}N_B(T)/T&\ge(c_W-\alpha^{-H})/H>0,\label{eq:act1}\\
 \limsup_{T\to\infty}N_B(T)/T&\ge(1-\alpha^{-1})c_W.\label{eq:act2}
\end{align}
Outside finitely many omitted origin children these activations have paired parents. Moreover
\begin{align}
 s_0^*(F(T))-s_0^*(T)&=b(F(T))-z(T)+O(1),\label{eq:cont}\\
 d(F(T))-d(T)&=b(F(T))-z(T)+O_W(1),\label{eq:dcont}\\
 e(T)&=2b(F(T))-2z(T)-s_0^*(T)+O_W(1).\label{eq:econt}
\end{align}
For each age \(h\) since last activation, the signed singleton and deactivation stocks \(s_h,z_h\) satisfy \(s_0=b\) and \(s_{h+1}(F(T))=s_h(T)-z_h(T)+O(1)\), with uniformly bounded error.
\end{theorem}
\begin{proof}
Our earlier local-discrepancy theorem \cite[Theorem 1]{liudiscrepancy} gives, for every fixed threshold \(M\), a fixed length bound \(L\) and a positive lower density \(\delta\) of raw starting positions with a discrepancy of absolute size \(>M\) in some interval of length at most \(L\). The sign convention is immaterial. Use \(M=4W+4\) and round each witness endpoint down to an even cut, changing the raw discrepancy by at most two. In pair coordinates this gives length at most \(R=\lceil L/2\rceil\) and \(|d(j)-d(i)|>2W+1\). Since the matched part changes by at most \(2W\), each such pair interval contains a singleton. At least \((\delta-o(1))T\) distinct pair starts below \(T\) are obtained from raw starts below \(2T\), and a singleton can serve at most \(R\) of them. The fixed right collar does not change the lower density, giving \(c_W=\delta/R\).

The affine lower bound on every arrow implies that a vertex of singleton age at least \(H\) before \(T\) has its unique \(H\)-ancestor below \(T\alpha^{-H}+O(1)\), with the constant independent of \(T,H\). Distinct such vertices have distinct ancestors by injectivity. The younger singletons have at most \(H\) vertices per activation root. Hence \(N_S(T)\le HN_B(T)+T\alpha^{-H}+O(1)\), proving \eqref{eq:act1}. For fixed age \(h\) its root lies below \(T\alpha^{-h}+O(1)\) and supplies at most one vertex of that age. If \(B_*=\limsup N_B(T)/T\), its upper density is at most \(B_*\alpha^{-h}\). Sum over \(h<H\), add the uniform old-age bound, take the upper limit first at fixed \(H\), then let \(H\) tend to infinity. This gives \(\limsup N_S(T)/T\le B_* /(1-\alpha^{-1})\) and \eqref{eq:act2}.

Every singleton is an activation or the unique image of a continuing singleton. Restricting the latter to child coordinate \(<F(T)\), rather than source \(<T\), changes only a bounded number of actual sources in a fixed collar of \(T\): the arrow displacement is bounded and \(F\) increases by at least one. The continuing source stock is \(s_0^*(T)-z(T)\), giving \eqref{eq:cont}. Use \(d=s_0^*+p\) and \eqref{eq:round} for the other two formulas. The same argument for a fixed age, with the same collar, proves its relation. The total relation was derived directly, not by summing infinitely many bounded errors.
\end{proof}

\begin{corollary}[Obstruction to joint locking]\label{cor:lock}
A fixed bounded-crossing pairing containing all native births cannot admit an ancestry in which paired sources always continue to paired targets together or terminate together, while singleton targets have singleton predecessors, even if the restriction is relaxed at \(o(T)\) singleton targets below \(T\).
\end{corollary}
\begin{proof}
Native births are paired, so only finitely many origin singleton roots and the \(o(T)\) permitted exceptions could activate. This contradicts \eqref{eq:act1}.
\end{proof}
This obstruction is to the prescribed combined source--target restrictions, not to half-density. It excludes neither moving crossing bounds nor an allocation with sufficiently many signed-balanced singleton activations.

\section{A different ancestry with two-vertex lifetimes}\label{sec:two}
Replace \(G\) entirely. In the ordered sign word of same-sign mixed groups combine every adjacent \((-,+)\) into a double demand token; otherwise retain singleton tokens of their own sign. Such adjacent patterns cannot overlap. The two nonlocal children of a double token cross the same ordinary lower level: all intervening pure positions are complete native pairs, hence the negative and positive steps have equal lower level.

\begin{lemma}[Group supply]\label{lem:supply}
For every sign and each lower ordinary level residue modulo three, the number of actual nonlocal children in \([u,v)\) in that class is at least \((v-u)/2000-O(1)\). Complete same-sign groups occur with bounded gaps on the source row.
\end{lemma}
\begin{proof}
The shared-head finite summary of Appendix \ref{app:head} at depth 21 certifies \(1000H_{\sigma,r}\ge w+207\) in all \(4\cdot2^{21}\) literal expansion states and twelve relative mixed-level columns. Every actual complete \(F^{21}\)-cell occurs among these states. Its initial level selects a column of even-start consecutive same-sign mixed pairs of the prescribed sign and child residue. The corresponding nonlocal children are distinct and lie in its next cell, of width at most twice the parent width. The cells partition the initialized ray and have uniformly bounded width. Dropping two partial boundary cells gives the bound for any interval. The complete parent-cell counts also give bounded gaps of the same-sign groups themselves.
\end{proof}

\begin{lemma}[Joint native-token supply]\label{lem:capacity}
For every actual parent cell \([F^{16}(i),F^{16}(i+1))\), let \(I_i=[F^{17}(i),F^{17}(i+1))\). There is a list of genuine native birth pairs entirely in \(I_i\), with size \(B_i\), and a unique assignment of demand tokens to completion cells in their chronological order with sizes \(D_i\), such that \(B_i-D_i\ge8\) for every cell.
\end{lemma}
\begin{proof}
Appendix \ref{app:capacity} checks the exact shared-head comparison on the parent and next child words: \(B_i\) counts births caused by a phase-zero \(d_*\) or complete internal opposite \((-,+)\) group in the parent, and the internal child token count is the number of internal same-sign groups minus adjacent \((-,+)\) transitions in their sign word. All 1,048,576 shared-head comparisons give margin at least ten. The native pairs counted are disjoint complete actual pairs within the child cell.

For the actual fringe use the parser that emits a group sign at its second event. A negative is held; the next positive emits a double or, if none is held, a positive singleton. A next negative emits the previously held singleton and is held itself. By Lemma \ref{lem:supply} this delay is bounded. Each token is uniquely owned by the cell of its emission event. The sequence of group signs emitted in a cell can contain at most one extra prepended sign for a group begun before the cell. There can be one pending negative on parser entry; any held on exit is not yet emitted. Every internal adjacent \((-,+)\) is joined by the parser even with the pending entrance. Thus if the internal group count and transition count are \(C,V\), the number of emitted tokens is at most \(C+1+1-V\). This is at most the internal count plus two. With the certified margin ten it leaves eight. All ownership is by real completion, not two copies at a boundary.
\end{proof}

\begin{theorem}[Native-only ancestry]\label{thm:two}
There exists a single strictly increasing sign-preserving partial injection \(G_b\) whose sources are native endpoints, whose targets are all nonlocal children except finitely many, and whose arrows point forward with bounded displacement from \(F\). Each chain has at most two physical vertices. Each native birth serves at most one token: using both endpoints for a double, and using exactly the corresponding endpoint for a singleton.
\end{theorem}
\begin{proof}
In each child cell select as many native pairs as there are demand tokens in Lemma \ref{lem:capacity}, in increasing order, and assign them to the ordered tokens. A double uses both signs, a singleton its one sign. The token order is the actual child order even for tokens begun earlier. Each selected source and group is unique. The map is increasing jointly across both signs. Native births not entirely counted by the parent cell's internal causes are not selected, hence can remain wholly terminal. The child-cell widths and actual completion delays have uniform finite bounds; the two-Lipschitz clock gives bounded displacement. Omit finitely many initial source cells so all arrows point forward by \eqref{eq:growth}. Native and nonlocal vertices are disjoint, so no target is ever used as a source. The result is on the entire actual ray and uses none of the first graph's reservations or payments.
\end{proof}

\section{All three colours on the native-only ancestry}\label{sec:three}
Keep \(G_b\), not \(G\). In the ordinary ledger pair every native pair and every double-token child pair, using both opposite raw digit units. Mixed pairs may be paired internally on this ledger. The native intervals have adjacent pure endpoints and the double child intervals are disjoint in the nonlocal subsequence; at most one interval of each kind can cross a cut. Let \(\mathcal S\) be the singleton child set outside the fixed origin exception, and put
\[
 s_b(t)=\sum_{\substack{w\in\mathcal S\\w<t}}\sigma(w),\qquad
 j(w)=2\ell(w)+2\bmod3,\qquad
 s_{b,j}(t)=\sum_{\substack{w\in\mathcal S\\w<t,\ j(w)=j}}\sigma(w).
\]

\begin{theorem}[Three-colour common realization]\label{thm:three}
In this one allocation there are compatible matches in the ordinary and auxiliary ledgers, with every auxiliary edge preserving its actual colour. Outside a fixed finite origin exception the only unmatched auxiliary units are one at each physical \(w\in\mathcal S\), of sign \(-\sigma(w)\) and colour \(j(w)\). The short mixed and common auxiliary edges have bounded crossing count. The other edges are two actual long forward bank edges per singleton, one in each colour other than \(j(w)\). If \(\Phi_j(t)\) is the signed bank crossing of colour \(j\), and \(e_j(t)\) the true prefix stock of that colour of \(e\), then
\begin{align}
 d(t)&=s_b(t)+O(1),& s_{b,j}(t)&=d(t)/3+O(1),\label{eq:level}\\
 \Phi_j(t)&=\tfrac23(d(F(t))-d(t))+O(1),\label{eq:bankj}\\
 e_j(t)&=\Phi_j(t)-s_{b,j}(t)+O(1).\label{eq:ej}
\end{align}
\end{theorem}
\begin{proof}
The ordinary statement in \eqref{eq:level} follows by partition into the opposite common pairs, with at most two crossing intervals and fixed origin exceptions. In the auxiliary ledger pay each same-sign mixed group with the two correct colours at its selected native source; pay opposite mixed groups internally. These are short edges with distinct endpoints. By the level arithmetic of Lemma \ref{lem:partition} the selected source of a child \(w\) retains colour \(j(w)\); an unused native endpoint retains all three colours.

There are three cases. If both native endpoints are unused, match all three colours directly. If both are selected, their double-token children have exactly equal lower integer level. The sources' two remaining units have identical colour and opposite signs, so they match directly; their two opposite terminal children have full triples, which match colour by colour. If one native endpoint serves a singleton \(w\), the other native partner \(x(w)\) pays the selected source's single residual colour \(j(w)\). Its two other units have sign \(\sigma(w)\) and can be paid to the corresponding two distinct opposite units at the terminal singleton \(w\). The unused unit there is of colour \(j(w)\) and opposite sign. These are the two bank edges, not part of the common-edge count. Their sources are earlier than their targets by growth and bounded native span after the omitted collar. No nonlocal child is a source, and distinct root families have disjoint endpoints. This exhausts all units except the singleton residuals and the fixed omitted units. The common edges of double-token children have bounded span by the true bounded group gaps; native common edges also have bounded span.

Each lower ordinary level \(k\) has signed crossing stock
\[
 \sum_{\substack{v<t\\\ell(v)=k}}\sigma(v)
      =\one_{d(t)>k}-\one_{0>k}.
\]
This is a telescope over the unit steps, independent of any frequency assumption. Summing over \(2k+2\equiv j\pmod3\) differs from \(d(t)/3\) by at most one. Complete opposite common pairs cancel at exactly the same lower level, so removing them changes any colour prefix only at the at most two crossing intervals, plus the fixed origin exceptions. This proves the per-colour formula in \eqref{eq:level}.

A singleton \(w\) with colour \(j(w)\ne j\) contributes precisely
\(\sigma(w)(\one_{x(w)<t}-\one_{w<t})\) to \(\Phi_j(t)\). The bank source \(x(w)\) is within a native-pair span of the chosen source, so \(|w-F(x(w))|\le C_3\). Replace \(x(w)<t\) with \(w<F(t)\): a mismatch is confined to a fixed collar by strict unit-step lower growth of \(F\), with distinct sources and distinct targets. The resulting total error is bounded independent of \(t\). Hence
\[
 \Phi_j(t)=\sum_{k\ne j}\bigl(s_{b,k}(F(t))-s_{b,k}(t)\bigr)+O(1).
\]
Apply \eqref{eq:level} to obtain \eqref{eq:bankj}. The short/common auxiliary crossing contributes only a bounded error, and the residual stock in colour \(j\) is \(-s_{b,j}(t)\), proving \eqref{eq:ej}.
\end{proof}
\begin{corollary}
For the second allocation, half-density holds if and only if \(\Phi_j(t)=o(t)\) for any one of the three colours.
\end{corollary}
\begin{proof}
Use \eqref{eq:bankj} and the inverse-bracket argument in Corollary \ref{cor:half}.
\end{proof}

\section{Conclusion}
The first allocation constrains the discrepancy via an actual laminar geometry at all ages, with a logarithmic common-age error, and identifies its colour obstruction by exclusive-face and child-clock conservation. The second allocation removes all long lifetimes and direct colour conversions while retaining all three actual residue classes. Neither controls the signed residual globally. The activation theorem explains why an attempt to avoid all new unmatched vertices under a fixed bounded-crossing rule cannot succeed. The needed cancellation is a signed effect; it is not implied by small maximum lifetime, a bound on common crossings, or separate sign or colour capacities. These identities do not prove sublinearity of the residuals, and capacities of the two alternative allocations cannot be combined without a new joint construction.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\appendix
\section{Ordered-reserve certificate}\label{app:reserve}
The following finite verification is independent of frequencies on the initialized word. Extend the empty word successively by one of the four literal pair types. At each extension test the raw word by taking run lengths with singleton boundary runs omitted. Reject if a run length exceeds two; stop successfully when the word has length at most one. Every actual finite factor and its prefixes survive, because the nonomitted lengths are complete actual runs and form a contiguous factor of the self-run word. The test may retain unrealized words; this is harmless for a uniform assertion.

For each terminal word at pair length 137 or 138 and each incoming mixed parity, form its pure-sign word \(P\). At odd incoming phase skip the first mixed event, finishing a group begun outside. Group remaining mixed signs in twos, appending their sign to a demand word \(G_0\) if they agree, and append a final unmatched mixed sign conservatively if present. Actual demands equal this word or omit its last sign.

For a scanned pure sign \(x\), the greedy matched-prefix update is
\[
 f_x(k)=k+\one_{k<|G_0|,\ (G_0)_k=x}.
\]
Maintain four states indexed by \(M\subseteq\{-,+\}\), storing the minimum matched prefix length among all deletion choices having already deleted the signs in \(M\). Initially only state \(\varnothing\) with length zero is accessible. Each scanned sign permits transitions
\[
 (M,k)\longmapsto(M,f_x(k)),\qquad
 (M,k)\longmapsto(M\cup\{x\},k)\quad(x\notin M).
\]
Take minima in each new state, ignoring inaccessible states. The update \(f_x\) is monotone, so by induction the minimum statistic is exact. The final minimum in mask \(\{-,+\}\) equals the full demand length exactly when every allowed joint deletion admits the ordered embedding. Greedy selects the earliest possible position and is complete for subsequences.

\[
\begin{array}{r|r|r|r}
\text{pair length}&\text{survivors}&\text{word/phase rows}&\text{failed rows}\\\hline
137&213002&426004&2\\
138&217098&434196&0
\end{array}
\]
The survivor counts at lengths 65, 80, 120 are 28730, 48934, 143930. Both signs occur, with minimum count of either pure sign equal to 18 at each of 137 and 138. The two 137 failures are not claimed actual occurrences. This proves Lemma \ref{lem:reserve}.

\section{Shared-head expansion and group supply}\label{app:head}
Let \(S_r(x)\) be the literal child word in Lemma \ref{lem:literal}. For each type \(x\) and \(0\le p<2^h\) define the depth-\(h\) word \(W_h(x,p)\) and outgoing head \(J_h(x,p)\). Set \(W_0(x,0)=x,J_0(x,0)=0\). For \(h\ge1\), put \(r=p\bmod2\), \(q=\lfloor p/2\rfloor\); for each successive \(y\in S_r(x)\), append \(W_{h-1}(y,q)\) and replace \(q\) by \(J_{h-1}(y,q)\). Finally set
\[
 J_h(x,p)=2q+(r\mathbin{\mathrm{xor}}\one_{x=b\text{ or }c}).
\]
The low bit changes exactly on a mixed event; upper bits of successive children are updated in their literal order. Induction over the clock proves every actual interval \([F^h(i),F^h(i+1))\) is one of these words. No free bit is independently reassigned to a neighbouring child.

For a word \(W\), record its total mixed increment \(V\), width \(w\), first and last nonzero signs \(f,l\) (zero when absent), and twelve counts \(H_{s,r}\), \(s=\pm1,\ r\bmod6\). Count consecutive nonzero equal-sign steps whose first step starts at relative mixed height \(r\); intermediate zero steps are allowed. Singleton counts vanish. In concatenating \(X,Y\), add widths and increments, take first/last signs in order, and set
\[
 H_{s,r}(XY)=H_{s,r}(X)+H_{s,r-V(X)}(Y)
       +\one_{l(X)=f(Y)=s,\ r\equiv V(X)-s\ (6)}.
\]
Only the last nonzero step of \(X\) and first of \(Y\) can create a new consecutive pair. Apply this recurrence at the shared-head concatenations. For all \(8,388,608\) depth-21 states the widths are 1592 to 8233, the minimum and maximum of the twelve counts are 2 and 246, and the minimum of \(1000H_{s,r}-w\) is 207. A zero count occurs at each smaller height \(1,\dots,20\). At heights 1--7 all 1016 states have literal-expansion controls. Integer comparisons fit signed 32-bit arithmetic.

For an actual cell of starting level \(a_0\bmod6\), desired child lower-level residue \(j\bmod3\) corresponds to \(r=2j-a_0\) for positive and \(r=2(j+1)-a_0\) for negative groups. These columns start the equal-sign pair at even absolute \(m\); they count complete disjoint actual mixed groups. Their distinct nonlocal targets lie inside the next clock cell. That cell's width is at most \(2w\). This proves Lemma \ref{lem:supply} after discarding the two partial end cells.

\section{Native-capacity summary}\label{app:capacity}
For each word \(W\) and incoming phase \(r=0,1\), denote by \(L_r(W)\) the number of phase-zero \(d_*\) positions plus complete internal grouped \((-,+)\) mixed pairs. Let \(C_r(W)\) count complete internal same-sign groups and \(V_r(W)\) the number of adjacent \((-,+)\) patterns in their ordered group-sign word. Store also the first/last signs of this word, and the mixed first/last signs, width, and mixed parity \(p(W)\). A single pair has \(L_0(d_*)=1\) and all other \(L,C,V=0\). As before a group beginning outside is not included internally.

For \(XY\) set \(r'=r\mathbin{\mathrm{xor}}p(X)\). A new internal crossing group occurs exactly when \(r'=1\) and both \(l(X),f(Y)\) are nonzero. Add one to \(L_r(X)+L_{r'}(Y)\) for crossing \((-,+)\), and one to \(C_r(X)+C_{r'}(Y)\) for crossing same-sign. The internal group-sign word is the concatenation of the internal words of \(X,Y\) with the optional crossing common sign between them. Add to \(V_r(X)+V_{r'}(Y)\) one for each \((-,+)\) transition across consecutive nonempty pieces of this concatenation; take their first/last metadata in order. This exact summary counts all internal groups, without an assumed incoming pending group.

Use the shared-head recursion of Appendix \ref{app:head}. For every \(x,p,r,s\) with \(p<2^h,\ r,s\in\{0,1\}\), compare
\[
 B_0=L_r(W_h(x,p)),\qquad
 D_0=C_s(W_{h+1}(x,p+2^hr))-V_s(W_{h+1}(x,p+2^hr)).
\]
They refer to the actual successive clocks, not independent parent and child factor choices. A complete native cause in the parent word supplies one available native pair in the child; the internal count \(C-V\) is the canonical token count of the group-sign word of that child. The exact complete table gives:
\[
\begin{array}{r|r|c|r|r}
h&\text{rows}&|W_h|\text{ range}&\min(B_0-D_0)&
     \min(100(B_0-D_0)-|W_h|)\\\hline
13&131072&63\text{--}320&-2&-271\\
14&262144&94\text{--}481&0&-116\\
15&524288&141\text{--}721&2&41\\
16&1048576&211\text{--}1081&10&769
\end{array}
\]
At height 16 the minimum of \(B_0-C_s\) is \(-14\); the double-token combination is essential in this certificate. The 1016 literal-expansion controls through height seven verify both the summary and outgoing head. The last margin combines with the actual two-token completion fringe of Lemma \ref{lem:capacity}, with no assumption of sign frequency or occurrence of every coherent head.
\end{document}